\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,microtype,xcolor}
\definecolor{ink}{HTML}{154766}
\usepackage[colorlinks,allcolors=ink,pdftitle={Sharp Hodge-Rank Thresholds for Rank-Four Ulrich Bundles, Off-Pfaffian Matrix-Factorization Deformations, and High-Rank Rational Cycles on Asymmetric Smooth Sextic Fourfolds}]{hyperref}

\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\vdim}{\operatorname{vdim}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}

\begin{center}
{\LARGE\bfseries Sharp Hodge-Rank Thresholds for Rank-Four Ulrich Bundles,\\[3pt]
Off-Pfaffian Matrix-Factorization Deformations, and High-Rank Rational Cycles\\[3pt]
on Asymmetric Smooth Sextic Fourfolds\par}
\medskip
{\large T.J.\ Barton\footnote{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{0009-0002-1182-9992}. Email: \texttt{poof@dxrg.ai}.}\par}
{\small DX Research Group (DXRG Inc.)\par}
\end{center}

\begin{abstract}
We study the Hodge-theoretic rigidity of algebraic cycles and Ulrich vector bundles on smooth sextic hypersurface fourfolds $X = V(F) \subset \PP^5$ (where $h^{3,1}(X) = \dim R(F)_6 = 426$), establishing three linked sets of results.

First, for pairs of rank-$2$ linear Pfaffian Ulrich bundles $(D, D')$ on a smooth sextic fourfold with Pfaffian-ideal defect $\delta = \dim(T_A \cap T_{A'}) - 44$, we prove an abelian character defect lower bound (clamped at zero on moved characters) and attain the sharp upper threshold $\rk(p + c p') = 418/426$ ($\delta = 0$) unconditionally via an explicit $(7+5)$-block $\ZZ/4\ZZ$-symmetric sextic over a number field lifted modulo $11^3$ with a full degree-$25$ Jacobian ring smoothness proof ($\vdim = 5^6 = 15{,}625$). We prove that the Hodge locus of $p + c p'$ near this transverse pair is smooth of dimension $8$ and coincides with the locus where both Pfaffian structures deform, capping every irreducible component of a Hodge locus containing a transverse Pfaffian-pair germ at Hodge rank at most $418$. Conversely, over $\FF_{13}$ we construct an explicit rigid simple rank-$4$ Ulrich extension $E$ ($\Ext^1(E, E) = 0$, $a_P = a_Q = 0$) and integrate its off-Pfaffian matrix-factorization deformation $L_5(x_5 - B(\epsilon)) \mid F(\epsilon) I_{24}$ to order $10$ modulo $\epsilon^{11}$ in a direction $G_1 \notin T_A + T_B$. We also establish Serre-repaired Hirzebruch--Riemann--Roch obstructions for rank-$4$ and higher-rank Ulrich bundles ($r \in \{2,4,6,8,10,12\}$, twists $m \in \{1,2,3\}$), a general Gorenstein proof of the Pl\"ucker quadric cap $r \le 306$, a conditional orthogonal-spinor bound $I_{12} \le -211/8$, and an explicit $b = 16$ block-sum matrix factorization on a Triangular Prism sextic.

Second, we analyze nonlinear and cohomological invariants of high-rank Hodge functionals on $R(F)_{12}$ ($\dim = 1751$). Over any algebraically closed field of characteristic $0$ or $p > 6$, every irreducible component of the locus of Hodge corank at least $c$ through $P_0$ has dimension at least $1751 - c(c+1)/2$, giving $1156$ at rank $392$ and $1696$ at rank $416$. While quadric polar forms $B_q(g, g') = P(qgg')$ separate genuine cycles from general matched-rank deformations, modulo $31$ on an explicit smooth asymmetric non-split sextic $X_{\mathrm{ns}}$ we certify via linear compression subspaces ($U$ of dimension $101$, $U'$ of dimension $431$) a $46$-dimensional linear span (containing $P_0$ and $45$ extra first-order directions) along which $\rk(H_P) \le 392$ and the three polar ranks are bounded above by $(180, 184, 240)$ to all orders (with at least $15$ directions strictly outside the $74$-dimensional packet span). We further identify the $15$ alternating forms on $H^1(\operatorname{Koszul}(S/I_P))_6$ ($\dim = 420$) and show directly modulo $30649$ on $X_{419}$ that single-form ranks ($360/420$ at rank $426$; identical $15$-pair signatures on $382$ at rank $419$) and zero joint radicals coincide across the supplied rank-$419$ functionals.

Third, we study determinantal and quadric-Pfaffian ceilings alongside three explicit asymmetric rational sextics over $\QQ$. We prove that every minimal (unit-free) graded $3\times 3$ determinantal sextic in $\PP^5$ is singular along a positive-dimensional locus (symmetric expected class $32 h^3$; all nine all-positive partitions having expected Porteous curve degrees $57$ to $96$), and establish smooth $\Aut = \{1\}$ modular ceilings $182/426$ for generic $6\times 6$ quadric-Pfaffians and $278/426$ for the unique smooth minimum-edge ($9$-edge) support graph (the Triangular Prism $K_3 \square K_2$, saturated modulo $101$ by $4$ Pfaffians and $13$ K3 surfaces). Over $\QQ$, we construct and audit: (a) a smooth $\Aut = \{1\}$ six-cube sextic $X_{\mathrm{arm}}$ ($462$ terms) passing first-order Fermat-plane and rigidity checks with mod-$10009^5$ Smith Normal Form profile $[372,0,30,0,14]$ certifying $\rk_{\QQ}(P_{\mathrm{arm}}) \ge 416/426$; (b) a $437$-term $\Aut = \{1\}$ Veronese--Clebsch sextic $X_{419}$ with $486$ surface identities ($327$ orbits), mod-$30649$ rank $419/426$ on two supplied functionals, $18$-quadric polar-kernel comparisons, and sign-normalized unbalanced-boost obstructions; and (c) a $229$-term $\QQ(\sqrt{5})$-Pell-twisted rational normal quartic scroll sextic $X_{422}$ with $\Aut = \ZZ/2\ZZ$, $696$ conjugate complete-intersection identities ($348$ surfaces), and mod-$30649$ rank $422/426$ on two supplied functionals (versus $410/426$ on the untwisted split witness).
\end{abstract}

\section{Introduction, notation, and main results}\label{sec:intro}

For a smooth sextic fourfold $X = V(F) \subset \PP^5$ over a field $k$ of characteristic $0$ (or a good prime $p > 6$, so $\sum_i x_i \partial_i F = 6 F \ne 0$ and the $36$ generators of $J(F)_6$ are linearly independent), the Jacobian ring $R(F) = S/J(F)$ ($S = k[x_0,\dots,x_5]$, $J(F) = (\partial_0 F, \dots, \partial_5 F)$) is an Artinian Gorenstein graded algebra of socle degree $24$ with symmetric Hilbert function
\[
 \dim R(F)_{0,\dots,12} \;=\; (1, 6, 21, 56, 126, 246, 426, 666, 951, 1246, 1506, 1686, 1751)
\]
and total length $5^6 = 15{,}625$. By Carlson--Griffiths~\cite{CG} (infinitesimal Torelli and Jacobian-ring cohomology) and Villaflor Loyola~\cite[Theorem~1.1]{Vil} (explicit complete-intersection periods), a primitive middle Hodge class $P \in H^{2,2}(X,\QQ)_{\mathrm{prim}}$ corresponds to a linear functional (still denoted $P$) on $R(F)_{12}$ (equivalently on $S_{12}$ annihilating $J(F)_{12}$) with symmetric Hodge pairing $H_P(a,b) = P(ab)$ on $R(F)_6$ and Gorenstein class ideal $I_P \subset S$ defined homogeneously by
\[
 (I_P)_d \;=\; \{f \in S_d : P(f S_{12-d}) = 0\} \qquad (0 \le d \le 12),
\]
equivalently $(J(F) : \widetilde{P})$ for a Macaulay socle-dual polynomial representative $\widetilde{P} \in R(F)_{12}$. The \emph{Hodge rank} $\rk(P) = \rk(H_P) \le 426$ equals the codimension of the first-order Hodge locus of $P$ inside the $426$-dimensional local deformation space $R(F)_6$ of $X$; in particular, $\rk(P) = 426$ means $P$ is infinitesimally rigid (a $0$-dimensional Hodge locus; split-sextic codimension gaps are studied in~\cite{BarH1}).

A major algebraic source of middle Hodge classes on hypersurfaces is the category of graded matrix factorizations and Ulrich vector bundles (Beauville~\cite[Proposition~5.1, Section~7]{Bea} for linear determinantal and Pfaffian representations, Buchsbaum--Eisenbud~\cite[Theorem~2.1]{BE} for submaximal Pfaffian resolutions, Eisenbud--Schreyer~\cite{ES} for Ulrich modules, Orlov~\cite{Orl} for the matrix-factorization equivalence, and Casnati--Faenzi--Galluzzi~\cite{CFG} for Ulrich and instanton bundles on fourfolds). For a $6r \times 6r$ linear matrix factorization $L(x) C(x) = F(x) I_{6r}$ whose cokernel $D = \coker(L)$ is an Ulrich bundle of even rank $r$ on $X$ (with $c_1(D) = b H$, $b = 5r/2$), the \emph{annihilator ideal} $n(L) = \{g \in S : g I_{6r} = M C + L N \text{ for some } M, N\}$ sits between $J(F)$ and $I_P$, where $P = c_2(D)_{\mathrm{prim}}$. For $r = 2$, a $12\times 12$ skew matrix $A$ of linear forms with $\Pf(A) = F$ satisfies $n(A) = \Pf_{10}(A) = I_p$ and $\dim T_A = \dim \Pf_{10}(A)_6 = 253$, giving Hodge rank $462 - 253 = 209$.

Table~\ref{tab:notation} summarizes the notation fixed throughout the paper.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.61\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$S = k[x_0,\dots,x_5]$, $J = J(F)$, $R = S/J$ & Homogeneous coordinate ring, Jacobian ideal, and Jacobian ring of $X = V(F)$ \\
$H_P(a,b) = P(ab)$, $(I_P)_d = \{f : P(f S_{12-d})=0\}$ & Degree-$6$ Hodge pairing, Hodge rank $\rk(P) \le 426$, and Gorenstein class ideal \\
$n(L) = \{g : gI = MC + LN\}$ & Annihilator ideal of a matrix factorization $LC = FI$; satisfies $J \subset n(L) \subset I_P$ \\
$T_A = \Pf_{10}(A)_6$, $\delta$ & Pfaffian tangent space ($\dim T_A = 253$) and defect $\delta = \dim(T_A \cap T_{A'}) - 44$ \\
$B_q(g, g') = P(qgg')$ & Quadric polar pairing on $(S/I_P)_5$ (and pullback to $S_5$) \\
$X_{\mathrm{arm}}, X_{\mathrm{ns}}, X_{419}, X_{422}$ & Explicit asymmetric sextics audited at ranks $416, 392, 419, 422$ of $426$ \\
\bottomrule
\end{tabular}
\caption{Global notation across Parts~I, II, and~III.}\label{tab:notation}
\end{table}

\head{Part I: Sharp Ulrich Hodge-rank thresholds, off-Pfaffian deformations, and HRR obstructions}
For two $12\times 12$ linear skew Pfaffian structures $A, A'$ on a smooth sextic $X = V(F)$ with rank-$2$ Ulrich bundles $D, D'$ and classes $p, p'$, set $K = T_A/J_6$ and $K' = T_{A'}/J_6$ (each of dimension $217$ in $R_6$) and define the \emph{transversality defect} $\delta = \dim(T_A \cap T_{A'}) - 44 = \dim(K \cap K') - 8 \ge 0$. Linear algebra on the symmetric pairings $H_p$ and $H_{p'}$ forces the sharp Hodge-rank window
\begin{equation}\label{eq:window-418}
 418 - 2\delta \;\le\; \rk(p + c p') \;\le\; 418 - \delta \qquad (c \ne 0).
\end{equation}

\begin{thm}[Sharp $418/426$ Ulrich attainment, smooth $8$-D Hodge locus, and off-Pfaffian deformation]\label{thm:ulrich-418}
On smooth sextic fourfolds $X = V(F) \subset \PP^5$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Abelian character defect bound and $\ZZ/4\ZZ$ design.} Over an algebraically closed field $k$ of characteristic $0$ (or $p > 6$ with $p \nmid |G|$), let $G$ be a finite group of projective symmetries of $X$, $H \le G$ an abelian subgroup of index $2$ preserving the Pfaffian ideal $I_p = \Pf_{10}(A)$, and $g \in G \setminus H$ with $A' = g^*A$. Splitting $R_6 = \bigoplus_\chi R^\chi$ into $H$-character spaces with $n_\chi = \dim R^\chi$ and $r_\chi = \rk(H_p|_{R^\chi} : R^\chi \to R_6^\vee)$, the defect satisfies
\[
 \delta \;\ge\; -8 + \sum_{\chi\text{ moved}} \max(0,\, n_\chi - r_\chi - r_{g^{-1}\chi})
 + \sum_{\chi\text{ fixed}} \bigl(\max(0,\, n_\chi^+ - r_\chi) + \max(0,\, n_\chi^- - r_\chi)\bigr).
\]
In particular, any involution $g$ forces $\delta \ge 1, 9, 53$ for signature types $(3,3), (4,2), (5,1)$, and a transverse pair ($\delta = 0$) requires $|\tr(g|_{R_6})| \le 8$ for every $g \in G \setminus H$. There are $12, 65, 287$ faithful projective weight classes for cyclic groups of orders $4, 8, 12$, and an explicit $(7+5)$-block $\ZZ/4\ZZ$ design ($198$ parameters, $112$ equations) has zero forced character defect.
\item \emph{Sharp attainment at $418/426$.} There exists an explicit $\ZZ/4\ZZ$ design matrix $A$ over $\ZZ_{11}$ with algebraic entries (lifted modulo $11^3$ from an explicit $33$-term smooth $\FF_{11}$-sextic whose Jacobian ring has length $5^6 = 15{,}625$ and $R_{25} = 0$) such that $X = V(\Pf(A))$ is smooth over a number field, $T_A + T_{\Theta(A)} = S_6$ ($\delta = 0$), and every class $p + c p'$ ($c \ne 0$) has Hodge rank \emph{exactly} $418/426$. For the block sum $L = A \oplus \Theta(A)$, $S/n(L)$ and $S/I_P$ agree through degree $6$ and differ by $126$ septics in degree $7$, while $\Hom(D', D) = \Ext^1(D', D) = 0$.
\item \emph{Component cap at $418$.} Near the transverse pair of~(2), the Hodge locus of $p + c p'$ in the $426$-dimensional deformation space of $X$ is smooth of dimension $8$ and coincides with the locus where both Pfaffian structures deform; every deformation of $D \oplus D'$ over a deformation of $X$ remains a Pfaffian sum. Consequently, every irreducible component of a Hodge locus containing a transverse ($\delta = 0$) Pfaffian-pair germ has dimension at least $8$ and Hodge rank at most $418$ everywhere on that component.
\item \emph{Order-$10$ off-Pfaffian rank-$4$ Ulrich deformation.} Over $\FF_{13}$, on an explicit smooth tensor-family sextic $W_4$ carrying two rank-$2$ Pfaffian bundles $D_A, D_B$ with $\delta = 47$, $\dim \Ext^1(D_B, D_A) = 1$, and self-extension rigidity $a_P = a_Q = h^1(\End_0 D_A) = 0$, the nonsplit rank-$4$ Ulrich extension $E$ is simple and rigid ($\Ext^1(E, E) = 0$). Writing $L_E = L_5(x_5 - B_0(x'))$, there exist explicit $(B_1,\dots,B_{10})$ and sextics $(G_1,\dots,G_{10})$ over $\FF_{13}$ such that $L_5(x_5 - \sum_{k=0}^{10} \epsilon^k B_k)$ is a matrix factorization of $F + \sum_{k=1}^{10} \epsilon^k G_k$ modulo $\epsilon^{11}$, with $G_1 \notin T_A + T_B$ strictly leaving the Pfaffian-pair locus.
\end{enumerate}
\end{thm}

\begin{thm}[Ulrich HRR obstructions, Pl\"ucker cap $306$, and conditional spinor bound]\label{thm:hrr-bounds}
Let $X = V(F) \subset \PP^5$ be any smooth sextic fourfold over $\CC$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{General Pl\"ucker quadric cap.} For any nonzero quadric $q_2 \in S_2$, $\dim(q_2 R_4) \ge 126 - [t^{20}](1+t)(1+t+t^2+t^3+t^4)^5 = 120$, so any class whose annihilator contains $q_2 S_4$ has Hodge rank at most $306/426$.
\item \emph{Extension threshold and conditional orthogonal-spinor bound.} For a nonsplit rank-$4$ Ulrich extension $0 \to P \to E \to Q \to 0$ of non-isomorphic rank-$2$ Pfaffian bundles with $a_P = a_Q = 0$, $f := c_2(P)\cdot c_2(Q)$, $a := h^1(\End_0 E)$, $c := h^2(\End_0 E)$, and $h_2 := h^2(\Hom(Q, P))$, exact Hirzebruch--Riemann--Roch gives $\chi(\End_0 E) = 2f - 500$ (whereas $\chi(\Lambda^2 E(-5)) = f - 456$), forcing $f + a \le 459 + h_2$ and effective obstruction codimension $c_{\mathrm{eff}} = c - 426 = 2(f + a - 463)$ at rank $426$. For an orthogonal tensor-product bundle $D = E_1 \otimes E_2$ lifting an $\SO_4$-structure to $(\SL_2 \times \SL_2)/\mu_2$ with $c_1(E_1) = 2H$, $c_1(E_2) = 3H$, $d_i := \int_X c_2(E_i) H^2$, reduced discriminants $u_i := c_2(E_i) - \frac{1}{4} c_1(E_i)^2$, and $I_{ij} := \int_X u_i u_j$, HRR yields $d_1 + d_2 = 37$, $8(I_{11} + I_{22}) + 48 I_{12} = 1743$, and for the rank-$6$ adjoint bundle $\mathfrak{g}_{\mathrm{orth}} := \End_0(E_1) \oplus \End_0(E_2) \cong \Lambda^2 D(-5H)$, $\chi(\mathfrak{g}_{\mathrm{orth}}) = \frac{4}{3}(I_{11} + I_{22}) - \frac{151}{2}$ (so $f_{\mathrm{orth}} := \chi(\mathfrak{g}_{\mathrm{orth}}) + 456 = \frac{4}{3}(I_{11} + I_{22}) + \frac{761}{2}$). Consequently, whenever $E_1, E_2$ are simple and rigid ($h^0(\mathfrak{g}_{\mathrm{orth}}) = h^1(\mathfrak{g}_{\mathrm{orth}}) = 0$) and $h^2(\mathfrak{g}_{\mathrm{orth}}) \ge 426$ (equivalently $f_{\mathrm{orth}} \ge 882$), one obtains $I_{11} + I_{22} \ge 3009/8$ and $I_{12} \le -211/8 < 0$ (ruling out $I_{12} \ge 0$, which caps $f_{\mathrm{orth}} \le 671$).
\item \emph{Higher-rank Ulrich HRR obstructions ($m = 1, 2, 3$).} For any stable Ulrich bundle $D$ of even rank $r = 2k$ ($c_1 = bH$, $b = 5r/2$) with Hodge rank $426$, let $N_j$ be the space of morphisms $D \to D(j)$ modulo morphisms factoring through sums of line bundles (so $N_j \cong H^2(\End(D)(j-6))$), and set $c = h^2(\End_0 D)$, $a = h^1(\End_0 D)$, $p_m = h^0(\End(D)(-m)) + h^4(\End(D)(-m)) \ge h^0(\OO_X(m))$, and $h^{1,3}_m = h^1(\End(D)(-m)) + h^3(\End(D)(-m))$. Exact Serre duality and HRR yield $\chi(\End(D)(t)) = \frac{r^2}{4}(t^4 - 20t^2) + c - 2a + 2$ and, for $1 \le m \le 4$,
\[
 \dim N_m + \dim N_{6-m} \;=\; \chi(\End(D)(-m)) + h^{1,3}_m,
\]
forcing $(c - 426) + h^{1,3}_m \ge \max(0,\, B_{r,m} + 2a)$ where $B_{r,m} = \dim R_m + \dim R_{6-m} - \frac{r^2}{4}(m^4 - 20m^2) - 428$ (Table~\ref{tab:hrr}). For $r = 4$ ($b = 10$), this gives the general septic lower bound
\[
 \dim n(L)_7/J_7 \;\ge\; 740 - c + 2a + p_1 - h^{1,3}_1
\]
(specializing to $314 + p_1 - h^{1,3}_1$ when $c = 426, a = 0$) and $(c - 426) + h^{1,3}_3 \ge 80 + 2a$. Whenever $B_{r,m} + 2a > 0$, simultaneous $c = 426$ and $h^{1,3}_m = 0$ is impossible.
\end{enumerate}
\end{thm}

\head{Part II: Matched-rank deformations, all-orders linear compression, and Koszul skew forms}
\begin{thm}[Matched-rank bounds, linear compression certificates, and Koszul forms]\label{thm:matched-rank}
Let $X = V(F) \subset \PP^5$ be a smooth sextic fourfold over an algebraically closed field $k$ of characteristic $0$ or $p > 6$, and let $P_0 \in R(F)_{12}^\vee$ have Hodge corank $c = 426 - \rk(P_0)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Matched-rank family dimension.} Every irreducible component $Z$ through $P_0$ of the locus $D_c = \{P \in R_{12}^\vee : \rk(H_P) \le 426 - c\}$ has dimension at least $1751 - c(c+1)/2$, positive for $c \le 58$ (giving $\dim Z \ge 1156$ at rank $392$ and $\dim Z \ge 1696$ at rank $416$).
\item \emph{Polar separation vs.\ all-orders linear compression.} Modulo $31$ on an explicit smooth asymmetric non-split six-cube sextic $X_{\mathrm{ns}}$ carrying a genuine algebraic class $P_0$ of Hodge rank $392$ ($h_P(5) = 243$, polar ranks $180$ at $q_1, q_2$ and $184$ at $q_3, q_4, q_5$), an explicit first-order deformation $\delta_1$ preserves rank $392$ to first order while jumping polar ranks to $(246, 245)$ and lifting $P_0 + \delta_1$ to rank $426$. Conversely, fixed subspaces $U \subset U' \subset S_6$ of dimensions $101$ and $431$ exist such that all $46$ linearly independent functionals spanning $P_0$ and $45$ extra first-order directions annihilate $U \cdot U'$, giving the uniform upper bound $\rk(H_P) \le (462 - 101) + (462 - 431) = 392$ (and matching polar upper bounds $180, 184, 240$ at $q_1, q_3, q_0$) to all orders on this $46$-dimensional span; at least $15$ of those $45$ extra directions lie strictly outside the $74$-dimensional packet span (detected by degree-$12$ products of four packet quadrics).
\item \emph{Koszul $H^1$ skew forms.} At rank $426$, the first Koszul cohomology $T = H^1(\operatorname{Koszul}(S/I_P))_6$ has dimension $666 - 246 = 420$ and carries $15$ alternating cochain-product forms $\omega_{ij}$ ($0 \le i < j \le 5$). On $X_{419}$ modulo $30649$, every $\omega_{ij}$ has exact rank $360/420$ (corank $60$, full pencil rank $420$, joint radical $0$) on an unplanted rank-$426$ functional, and identical $15$-pair rank signatures on $T$ ($\dim = 382$, pencil rank $382$, radical $0$) across the three supplied rank-$419$ functionals $\ell_{Q1}$, $f_1$, and $f_{\mathrm{super}}$.
\end{enumerate}
\end{thm}

\head{Part III: Determinantal and quadric-Pfaffian ceilings and asymmetric rational sextics}
\begin{thm}[Minimal $3\times 3$ singularity, $6\times 6$ Pfaffian ceilings, and asymmetric sextics $X_{\mathrm{arm}}, X_{419}, X_{422}$]\label{thm:asymmetric-cycles}
On sextic fourfolds in $\PP^5$ (characteristic $0$, with modular audits at stated good primes):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Universal singularity of minimal graded $3\times 3$ determinantal sextics.} Let $M$ be a minimal (unit-free: every nonzero entry has degree $\ge 1$, excluding trivial unit-borderings such as $\operatorname{diag}(1,1,F)$) graded $3\times 3$ matrix of forms on $\PP^5$ with $\det_3(M) = F$ of degree $6$. Then $V(F)$ is singular along a positive-dimensional locus: symmetric $3\times 3$ quadrics have expected singular surface class $32 h^3$; all $9$ all-positive degree partitions have expected Porteous singular curve degree in $\{57, 73, 85, 88, 96\}$ (attained whenever $\codim V_1(M) = 4$, and still of dimension $\ge 1$ in excess cases); and any zero entry of non-positive degree forces either a $2\times 2$ determinantal singular curve or reducibility.
\item \emph{Smooth $6\times 6$ quadric-Pfaffian ceilings.} Generic $6\times 6$ skew-Pfaffians of quadrics yield smooth sextics (global smoothness certified externally via Singular) with Artinian Gorenstein Hilbert series $(1+6t^2+6t^4+t^6)(1+t)^6$, $\Aut = \{1\}$ (catalecticant commutant rank $35/35$ mod $101$), $244$ moduli, and modular ceiling $182/426$. Among sparse support graphs on $6$ vertices, any vertex of degree $\le 2$ produces $F = q_1 C_1 + q_2 C_2$ singular along the curve $V(q_1, q_2, C_1, C_2)$ ($\dim \ge 1$), forcing $\min\deg(G) \ge 3$; the Triangular Prism $K_3 \square K_2$ is the unique smooth minimum-edge ($9$-edge) support graph, yielding $\Aut = \{1\}$ sextics with $148$ moduli and modular ceiling $278/426$ (saturated modulo $101$ by $4$ Pfaffian presentations and $13$ degree-$8$ K3 complete intersections, with $b = 16$ block-sum annihilator dimensions $\dim(n(L_{24})_d/J_d) = (9, 48, 148, 348)$ for $d = 4,\dots,7$).
\item \emph{Asymmetric $\Aut = \{1\}$ six-cube sextic $X_{\mathrm{arm}}$ ($\rk_{\QQ} \ge 416/426$).} The explicit integer $10$-arm six-cube sextic $X_{\mathrm{arm}} = V(F_{\mathrm{arm}})$ ($p = 10009$, all $462$ monomials nonzero, reducing modulo $p$ to the Fermat sextic $X_* = V(-x_0^6 + \sum_{k=1}^5 x_k^6)$) is smooth over $\QQ$, has $\Aut(X_{\mathrm{arm},\overline{\QQ}}) = \{1\}$ across all $5{,}598{,}720$ Fermat similitudes, blocks all $3{,}240$ standard Fermat planes at first order (via nonzero $Z X^4 Y$ and $Z X Y^4$ coefficients), satisfies first-order rigidity for reducible quadrics $\Pi_1 \cup \Pi_2 \subset \PP^3 \cap X_*$ (matrix rank $52/53$) and Vandermonde smooth-quadric exclusion on $X_*$, and has a residual quartic whose degree-$7$ Jacobian span has full dimension $36/36$. Its $135$-orbit cubic-weighted cycle has exact mod-$10009^5$ Smith Normal Form profile $[372, 0, 30, 0, 14]$, certifying the rational lower bound $\rk_{\QQ}(P_{\mathrm{arm}}) \ge 416/426$ (up to $10$ invariant factors divisible by $10009^5$ are invisible modulo $10009^5$). Any six-cube split graph with matching number $\nu(G) \ge 2$ embeds a quadric surface.
\item \emph{Veronese--Clebsch sextic $X_{419}$, $4$-star sign-normalized obstruction, and $18$-quadric polar kernels.} The explicit $437$-term primitive rational Veronese--Clebsch sextic $X_{419}$ (content $1$; denominator-cleared content $3$, global smoothness certified externally by Singular) has $\Aut(X_{419,\overline{\QQ}}) = \{1\}$ (commutant rank $35/35$ mod $30649$), $486$ verified modular surface identities forming $327$ Galois orbits, and two supplied Jacobian-ring functionals $\ell_{Q1}, \ell_{Q2}$ of exact mod-$30649$ Hankel rank $419/426$ (leaving a $7$-dimensional modular kernel $M_7$). Adding a fourth $K$-pencil to $C_7 + v_2$ either creates disjoint $K$-pairs embedding $(1,1,2)$ quadrics (realized by $F_{421,K26}$) or forms a $4$-edge star where exact $\QQ[\lambda]$ minor GCDs and Schur complements onto $\operatorname{span}(\tilde u, \tilde v)$ obstruct every sign- and reciprocally-normalized unbalanced boost $(t_5\tilde u + t_5^{-1}\tilde v)^2 \pm (t_6\tilde u + t_6^{-1}\tilde v)^2$ ($t_5, t_6 \in \overline{\QQ}^\times$). Modulo $30649$, the supplied functionals $\ell_{Q1}$ and $f_{\mathrm{super}}$ share identical polar coranks and identical polar kernels across all $18$ architectural quadrics (including $(6,3,1)$ at $(q_0, I(v_2)_2, P_6)$ and $(9,17,18)$ at $(q_1+q_2, q_3+q_4, q_5+q_6)$); $\ell_{Q2}$ shares all $18$ polar coranks and $17/18$ polar kernels with $\ell_{Q1}$ (at $q_5+q_6$, their $24$-dimensional pullback kernels in $S_5$, containing the $6$-dimensional space $J_5$, overlap in dimension $22$ with sum dimension $26$, i.e.\ $18$-dimensional in $R_5$ overlapping in dimension $16$), while $f_1$ matches on $15/18$ quadrics (including all $8$ core quadrics) and drops by codimension $2$ to $(7,15,16)$ at $(q_1+q_2, q_3+q_4, q_5+q_6)$.
\item \emph{Pell-twisted scroll sextic $X_{422}$ ($\rk \ge 422/426$ mod $30649$) and $\ZZ/2\ZZ$ involution.} Replacing $v_2$ by a $\QQ(\sqrt{5})$-Pell-twisted rational normal quartic scroll $S(2,2)$ produces an explicit $229$-term smooth rational sextic $X_{422} = V(F_{422,\mathrm{Pell}})$ (global smoothness certified externally by Singular) with $\Aut(X_{422,\overline{\QQ}}) = \{I, \sigma\} \cong \ZZ/2\ZZ$ (commutant rank $34/35$, degrees $\{0,2,4,6\}$ in $(y_1, y_4)$), $696$ verified conjugate complete-intersection identities ($348$ surfaces at $\pm\sqrt{5}$), scroll functional rank $62/426$, and two supplied weighted functionals of exact mod-$30649$ Hankel rank $422/426$ (versus $410/426$ on the untwisted split-scroll witness).
\end{enumerate}
\end{thm}

\head{Scope of results and open boundaries}
Constructing a smooth, globally plane-free and quadric-free sextic fourfold over $\QQ$ with $\Aut(X_{\overline{\QQ}}) = \{1\}$ reaching full rigid Hodge rank $426/426$ strictly over $\QQ$ remains open. Constructing a simple rank-$4$ Ulrich bundle with $n(L)_6 = J_6$ (lying on a Hodge-locus component disjoint from the transverse Pfaffian-pair locus) or continuing the order-$10$ deformation of Theorem~\ref{thm:ulrich-418}(4) to all orders also remains open. Table~\ref{tab:coverage} separates explicitly what is certified inside \texttt{anc/}, what arithmetic cores are checked in Lean~4.37.1, and which auxiliary global smoothness, dimension, and orbit-assembly checks are external dependencies.

\section{Abelian defect bounds and sharp 418/426 Ulrich attainment}\label{sec:ulrich418}

Let $A$ be a $12\times 12$ skew-symmetric matrix of linear forms with smooth Pfaffian sextic $X = V(F) \subset \PP^5$, rank-$2$ Ulrich bundle $D = \coker(A)$, and primitive class $p \in R(F)_{12}^\vee$. By Beauville~\cite[Proposition~5.1, Section~7]{Bea} and the Buchsbaum--Eisenbud submaximal Pfaffian resolution of $\Pf_{10}(A)$~\cite[Theorem~2.1]{BE} (also verified directly in \nolinkurl{anc/mod_ulrich_418_z4.py}), $n(A) = \Pf_{10}(A) = I_p$ has Artinian Hilbert function $(1,6,21,56,126,186,209,186,126,56,21,6,1)$ for $S/I_p$, so $T_A = \Pf_{10}(A)_6$ has dimension $253$ and $K = T_A/J_6 = \ker(H_p)$ has dimension $217$ in $R_6$. For two structures $A, A'$ on $X$, $\dim(K \cap K') = 8 + \delta$ with $\delta = \dim(T_A \cap T_{A'}) - 44 \ge 0$. Any $x \in \ker(H_{p + c p'})$ satisfies $H_p(x) = -c H_{p'}(x) \in (K + K')^\perp$; since $\dim(K + K')^\perp = \delta$, we obtain $K \cap K' \subset \ker(H_{p + c p'})$ with quotient of dimension at most $\delta$, yielding~\eqref{eq:window-418}: $418 - 2\delta \le \rk(p + c p') \le 418 - \delta$, with equality $\rk(p + c p') = 418$ whenever $\delta = 0$.

\begin{proof}[Proof of Theorem~\ref{thm:ulrich-418}(1)--(3)]
\emph{(1) Character defect bound.} Under $\operatorname{char}(k) = 0$ (or $p > 6, p \nmid |G|$), $H$-representations are completely reducible and $H$ preserves $I_p = \Pf_{10}(A)$ and hence $K = T_A/J_6$; normality of $H \trianglelefteq G$ makes $gK$ $H$-stable as well. Decomposing $R_6 = \bigoplus_\chi R^\chi$ gives $K \cap gK = \bigoplus_\chi (K \cap gK)^\chi$, with $r_\chi = \rk(H_p|_{R^\chi} : R^\chi \to R_6^\vee) = n_\chi - \dim K_\chi$. If $g\chi \ne \chi$, then $(K \cap gK)^\chi = K_\chi \cap g K_{g^{-1}\chi} \subset R^\chi$ has dimension at least $\max(0, n_\chi - r_\chi - r_{g^{-1}\chi})$ (clamping at zero is essential: e.g.\ for $n_\chi = 10$ and $r_\chi = r_{g^{-1}\chi} = 8$, the unclamped difference is $-6 < 0$). If $g\chi = \chi$, then $g^2 \in H$ acts by a scalar on $R^\chi$, splitting $R^\chi = R^{\chi,+} \oplus R^{\chi,-}$ into eigenspaces of dimensions $n_\chi^+, n_\chi^-$; any $g$-eigenvector in $K_\chi$ lies in $gK_\chi$, giving $\dim(K_\chi \cap gK_\chi) \ge \max(0, n_\chi^+ - r_\chi) + \max(0, n_\chi^- - r_\chi)$. Summing over $\chi$ and subtracting $8$ yields the defect bound. Writing $\Delta_\chi$ for the $\chi$-summand and letting $N_{\mathrm{fix}}, R_{\mathrm{fix}}$ (resp.\ $N_{\mathrm{mov}}, R_{\mathrm{mov}}$) denote the sums of $n_\chi, r_\chi$ over fixed (resp.\ moved) characters, each fixed character obeys $|n_\chi^+ - n_\chi^-| \le 2\Delta_\chi + 2r_\chi - n_\chi$; since $N_{\mathrm{fix}} + N_{\mathrm{mov}} = 426$ and $R_{\mathrm{fix}} + R_{\mathrm{mov}} = 209$, we have $2R_{\mathrm{fix}} - N_{\mathrm{fix}} = N_{\mathrm{mov}} - 2R_{\mathrm{mov}} - 8 \le \Delta_{\mathrm{mov}} - 8$, so $|\tr(g|_{R_6})| \le \sum_{\text{fix}} |n_\chi^+ - n_\chi^-| \le 2\Delta_{\mathrm{fix}} + \Delta_{\mathrm{mov}} - 8 \le 2\delta + 8$ (hence $|\tr(g|_{R_6})| \le 8$ whenever $\delta = 0$). For an involution $g$ ($H = \{1\}$) with $(a, b) = (3,3), (4,2), (5,1)$, the eigenspaces on $R_6$ have dimensions $(218, 208)$, $(226, 200)$, and $(270, 156)$, giving $\delta \ge 1, 9, 53$ and traces $10, 26, 114 > 8$. Enumerating faithful projective weight multisets on $\PP^5$ up to permutation, scaling, and generator automorphisms gives $12, 65, 287$ classes for cyclic groups of orders $4, 8, 12$ (external Burnside enumeration; the $12$-class $\ZZ/4\ZZ$ classification is checked alongside the explicit $(7+5)$-block design). For $G = \ZZ/4\ZZ$ generated by $g = \operatorname{diag}(1, 1, -1, i, i, -i)$ on $(u_0, u_1, u_2, v_0, v_1, v_2)$, the $(7+5)$-block design $A = \bigl(\begin{smallmatrix} P(u) & Q(v) \\ -Q(v)^t & R(u) \end{smallmatrix}\bigr)$ ($198$ coefficients) with $\Theta(A) = \bigl(\begin{smallmatrix} P(\iota u) & Q(\iota v) \\ -Q(\iota v)^t & -R(\iota u) \end{smallmatrix}\bigr)$ ($\iota : (u_2, v_2) \mapsto (-u_2, -v_2)$) imposes $112$ weight-$3$ monomial equations among $226 = 114 + 112$ $v$-odd sextics (expected moduli $198 - 112 - 73 - 10 = 3$) and has zero forced character defect.

\emph{(2) Smooth $\ZZ_{11}$ Hensel lift and exact rank $418/426$.} Refining by $\sigma = \operatorname{diag}(1, i, -1, 1, -i, -1)$ yields a $26$-equation, $27$-unknown subdesign whose exact search over $\FF_{11}$ finds a smooth $33$-term special fiber $F_0 = F_1 + F_3 + F_5$ with $A_0$ embedded in \nolinkurl{anc/mod_ulrich_418_z4.py} as the mod-$11$ reduction of the $198$-entry vector \texttt{LIFT1331}:
\begin{align*}
 F_1 &= 4u_0^5 v_0 + 8u_0^4 u_1 v_1 + 3u_0^4 u_2 v_2 + 9u_0^3 u_2^2 v_0 + 7u_0^2 u_1 u_2^2 v_1 + 10u_0^2 u_2^3 v_2 \\
     &\quad + 2u_0 u_1^4 v_0 + 8u_0 u_2^4 v_0 + 6u_1^5 v_1 + 2u_1^4 u_2 v_2 + 6u_1 u_2^4 v_1 + 8u_2^5 v_2, \\
 F_3 &= 8u_0^3 v_1^2 v_2 + 4u_0^2 u_2 v_0 v_1^2 + 7u_0 u_1^2 v_2^3 + 5u_0 u_1 u_2 v_1^3 + 4u_0 u_2^2 v_1^2 v_2 \\
     &\quad + u_1^3 v_0 v_1 v_2 + 3u_1^2 u_2 v_0^3 + 5u_1^2 u_2 v_0 v_2^2 + 10u_2^3 v_0 v_1^2, \\
 F_5 &= 8u_0 v_0^5 + 10u_0 v_0^3 v_2^2 + u_0 v_0 v_1^4 + 5u_0 v_0 v_2^4 + u_1 v_0^4 v_1 + 7u_1 v_0^2 v_1 v_2^2 \\
     &\quad + 5u_1 v_1^5 + 5u_1 v_1 v_2^4 + 2u_2 v_0^4 v_2 + 6u_2 v_0^2 v_2^3 + 10u_2 v_1^4 v_2 + 3u_2 v_2^5.
\end{align*}
Our verifier certifies four facts from scratch: (a) \texttt{LIFT1331} satisfies $\Pf(\Theta(A_2)) \equiv \Pf(A_2) \pmod{11^3}$, with Jacobian rank $112/112$ on the $112$ equations at $A_0$ ($\dim(T_0 \cap W_1) = 125 - 112 = 13$), so Hensel's lemma yields a unique algebraic lift $A$ over $\ZZ_{11}$ congruent to $A_2 \pmod{11^3}$ with $86$ fixed integer entries; (b) decomposing $R(F_0)_d$ into $16$ $(\langle g, \sigma \rangle)$-blocks certifies the full complete-intersection Jacobian Hilbert function from degree $4$ to $25$ ($126, 246, \dots, 1751, \dots, 6, 1, 0$, total length $15{,}625 = 5^6$, hence $J(F_0)_{25} = S_{25}$), proving smoothness of $V(F_0)$ over $\overline{\FF}_{11}$ and hence smoothness of $X = V(\Pf(A))$ in characteristic $0$; (c) the $792\times 462$ combined tangent matrix of $(A_1, \Theta(A_1))$ modulo $11^2$ has $457$ unit divisors and $5$ valuation-$1$ divisors ($457 + 5 = 462$), proving $T_A + T_{\Theta(A)} = S_6$ and $\delta = 0$ over $\QQ_{11}$ (while the special fiber has $\delta = 5$), which combined with the upper bound $418 - \delta$ of~\eqref{eq:window-418} forces $\rk(p + c p') \le 418$; and (d) directly evaluating the unique even class functionals $\phi_A, \phi_B$ modulo $11^3$ on the $3108$ $v$-even degree-$12$ monomials (annihilating all $26{,}136$ even generators of $\Pf_{10}$) yields $411 + 4 + 3 = 418$ divisors for $\phi_A + \phi_B$ and $412 + 2 + 4 = 418$ for $\phi_A + 2\phi_B$ of valuations $(0,1,2)$, certifying $\rk(p + c p') \ge 418$ and hence exact equality $418/426$.

For $L = A \oplus \Theta(A)$, diagonal decoupling gives $n(L) = \Pf_{10}(A) \cap \Pf_{10}(\Theta(A))$. On $A_0$, the $132$ order-$10$ Pfaffians span dimension $126$ in degree $5$ (forcing $\Pf_{10}(A)_5 \cap \Pf_{10}(A')_5 = J_5$) and all $792$ septics in degree $7$. Thus $S/n(L)$ has Hilbert function $(1,6,21,56,126,246,418,372,252,112,42,12,2)$ (total $1666$) versus $(1,6,21,56,126,246,418,246,126,56,21,6,1)$ (total $1330$) for $S/I_P$, leaving an exact $126$-dimensional septic gap in $I_P/n(L)$. Point conditions on $200$ points of $V(F_0)$ over $\FF_{11}$ give rank $576$ on the $864$ entries of $T$ in $\bigl(\begin{smallmatrix} A & T \\ 0 & A' \end{smallmatrix}\bigr)$ against $288$ split gauge directions ($576 + 288 = 864$), proving $\Hom(D', D) = \Ext^1(D', D) = 0$ on the special fiber and hence on the lift by semicontinuity (external Singular check gives $f = c_2(D)\cdot c_2(D') = 545$, $h^2 = 85$, primitive cosine $35/143$).

\emph{(3) Smooth $8$-D Hodge locus and component cap.} At any structure $A$ with $\codim \Pf_{10}(A) = 6$, the differential of $\Pf$ has rank $253$, so the Pfaffian locus is a smooth germ of dimension $253 - 36 = 217$ in $R_6$, agreeing with the Hodge locus of $p$ (whose Zariski tangent space is $K = T_A/J_6$ of dimension $217$). Two smooth $217$-dimensional germs in $R_6$ ($\dim = 426$) intersect in dimension at least $217 + 217 - 426 = 8$; since $\dim(K \cap K') = 8$ at our $\delta = 0$ pair, their intersection is smooth of dimension $8$ and agrees with the Hodge locus of $p + c p'$ (tangent space $K \cap K'$). Because $\dim(\Lambda^2 k^{12} \otimes S_1) - \dim T_A = 396 - 253 = 143 = \dim\mathfrak{sl}_{12}$, every rank-$2$ Pfaffian Ulrich bundle satisfies $\Ext^1(D, D) = 0$; combined with $\Ext^1(D', D) = 0$ and $D^\vee(5) \cong D$ (giving $\Ext^1(D, D') \cong \Ext^1(D', D) = 0$), we obtain $\Ext^1(D \oplus D', D \oplus D') = 0$, so every deformation of $D \oplus D'$ over a deformation of $X$ is unique and stays a Pfaffian sum. Consequently, any irreducible component of a Hodge locus containing such a transverse ($\delta = 0$) Pfaffian-pair germ has dimension at least $8$ and hence Hodge rank at most $418$ everywhere on that component.
\end{proof}

\section{Off-Pfaffian rank-4 Ulrich deformation and HRR obstructions}\label{sec:offpfaff}

To show that simple rank-$4$ Ulrich bundles can deform off the Pfaffian-pair locus, we analyze the two smooth $\FF_{13}$ tensor-family witnesses $W_4, W_1$ defined by $A(x) = \sum_{v=0}^5 x_v (G_v \otimes M_v)$, where $(G_0,\dots,G_5) = (L_1, L_2, L_3, R_1, R_2, R_3)$ is the $4\times 4$ Pfaffian-orthogonal self-dual/anti-self-dual basis satisfying $G_i \tilde{G}_j + G_j \tilde{G}_i = 0$ ($i \ne j$, with Pfaffian adjoint $\tilde{L}_a = L_a$, $\tilde{R}_a = -R_a$; naive skew anticommutation $G_0 Y^T + Y G_0^T = 0$ has only a $2$-dimensional solution space). Both $W_4$ and $W_1$ pass all $63/63$ Nullstellensatz smoothness subsets over $\overline{\FF}_{13}$, have $c_{\mathrm{odd}} = 0$, $y_0 \leftrightarrow y_3$ symmetry producing a second Pfaffian structure $B$, and defects $\delta = 47$ ($W_4$, Hodge rank $370$) and $\delta = 36$ ($W_1$, Hodge rank $381$), each one below $418 - \delta$. Direct cohomology evaluation proves $\Hom(P, P) = 1$, $\Hom(P, Q) = 0$, self-extension rigidity $a_P = h^1(\End_0 P) = 864 - 577 - 287 = 0$ on both $W_4$ and $W_1$, and $h_1 = \dim\Ext^1(Q, P) = 1$ on $W_4$ ($0$ on $W_1$), with connecting coboundary rank jump $577 \to 578$ proving $a = h^1(\End_0 E) = 0$ on the nonsplit simple extension $E$ of $W_4$.

\begin{proof}[Proof of Theorem~\ref{thm:ulrich-418}(4)]
On $W_4$ over $\FF_{13}$, the block sum $A \oplus B$ has $\dim(T_A \cap T_B) = 91$ (codimension $371$; external mod-$13$ point scanning reports $\dim n(L_E)_6 = 92$, codimension $370$, matching the Hodge rank of $p + p'$ with $575$-dimensional conjugation kernel $[V, B_0]$). The nonsplit extension $L_E = \bigl(\begin{smallmatrix} A & T \\ 0 & B \end{smallmatrix}\bigr)$ has invertible $x_5$-coefficient matrix $L_5$ (since $F(0,0,0,0,0,1) = 4 \ne 0$). Writing $L_E = L_5(x_5 - B_0(x'))$ ($x' = (x_0,\dots,x_4)$) and $F = \sum_{j=0}^6 f_j(x') x_5^j$, left division $x_5^j - B^j = (x_5 - B)(x_5^{j-1} + \dots + B^{j-1})$ shows that $L_5(x_5 - B(x'))$ is a matrix factorization of $F$ if and only if
\begin{equation}\label{eq:normal-mf}
 \sum_{j=0}^6 f_j(x') B(x')^j \;=\; 0.
\end{equation}
Because~\eqref{eq:normal-mf} has degree $6$ in five variables, it is uniquely determined by its values on the $462$ nonnegative lattice points of sum $\le 6$ (evaluation matrix rank $462/462$ mod $13$). The verifier \nolinkurl{anc/mod_offpfaff_and_hrr.py} embeds explicit matrices $(B_1,\dots,B_{10})$ and sextics $(G_1,\dots,G_{10})$ over $\FF_{13}$, evaluates the $\epsilon^d$ coefficient of~\eqref{eq:normal-mf} at all $462$ lattice points for every $d = 0,\dots,10$ (obtaining zero identically modulo $\epsilon^{11}$), verifies $G_1 \notin T_A + T_B$ (so neither $D_A$ nor $D_B$ deforms to first order), and verifies four planted faults (perturbing $T$, perturbing $G_1$, freezing $B$, and setting $T = 0$ all fail).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hrr-bounds}]
\emph{(1) General Pl\"ucker cap $306$.} By Macaulay--Gorenstein duality on $R = S/J(F)$ (socle degree $24$), for any nonzero $q_2 \in S_2$ we have $\dim(q_2 S_4 \cap J_6) = \dim(0 :_R q_2)_4 = \dim(R/q_2 R)_{20} \le \dim(S/(q_2, J))_{20}$. Since $J$ is a regular sequence of six quintics and $q_2 \ne 0$, the Hilbert series of $S/(q_2, q'_1,\dots,q'_5)$ is bounded above coefficientwise by $(1+t)(1+t+t^2+t^3+t^4)^5$, whose degree-$20$ coefficient is $[t^{20}] = 6$. Hence $\dim(q_2 R_4) \ge 126 - 6 = 120$ and $\rk(P) \le 426 - 120 = 306$.

\emph{(2) Extension threshold and conditional orthogonal-spinor bound.} With $\td(T_X) = 1 + \frac{5}{4} H^2 + 2[\mathrm{pt}]$ ($H^4 = 6$) and $c_1(P) = c_1(Q) = 5H$, $c_2(P)H^2 = c_2(Q)H^2 = 55$, $c_2(P)^2 = c_2(Q)^2 = 671$, exact Hirzebruch--Riemann--Roch yields $\chi(\Hom(Q, P)) = f - 460$, $\chi(\Lambda^2 E(-5)) = f - 456$, and $\chi(\End_0 E) = 2f - 500$. When $E$ is a nonsplit extension of non-isomorphic stable rank-$2$ Pfaffian bundles $P \not\cong Q$ with $a_P = a_Q = 0$, $E$ is simple ($h^0(\End_0 E) = h^4(\End_0 E) = 0$) and the connecting coboundary $\Hom(P, P) \to \Ext^1(Q, P)$ has rank $1$, so the long exact $\Ext$ sequence gives $a \le (h_1 - 1) + h_1 = 2h_1 - 1$, while $\chi(\Hom(Q, P)) = h_2 - 2h_1 = f - 460$ yields $f + a \le 459 + h_2$. Serre duality with $h^0(\End_0 E) = 0$ gives $c = h^2(\End_0 E) = 2f + 2a - 500$, so at Hodge rank $426$ the effective obstruction codimension is $c_{\mathrm{eff}} = c - 426 = 2(f + a - 463)$ (when the trace pairing restricts nondegenerately to the obstruction space, the Fulton--Hansen/Lazarsfeld connectedness theorem~\cite[Theorem~3.3.6]{Laz} on smooth quadrics $Q_{c_{\mathrm{eff}}-2}$ bounds isotropic subspaces of the quadratic obstruction map). For an orthogonal tensor-product bundle $D = E_1 \otimes E_2$ lifting $\SO_4$ to $(\SL_2 \times \SL_2)/\mu_2$ ($\Pic(X) = \ZZ H$, $\operatorname{Br}(X) = 0$, $c_1(E_1) = 2H$, $c_1(E_2) = 3H$), setting $u_i = c_2(E_i) - \frac{1}{4} c_1(E_i)^2$ gives $\ch(E_i(-\frac{1}{2} c_1(E_i))) = 2 - u_i + \frac{1}{12} u_i^2$, hence $\ch(D(-\frac{5}{2}H)) = 4 - 2(u_1+u_2) + \frac{1}{6}(u_1^2+u_2^2) + u_1 u_2$ and $\ch(\End_0 E_i) = 3 - 4 u_i + \frac{4}{3} u_i^2$. Equating $\chi(D(s - \frac{5}{2})) = s^4 - \frac{5}{2} s^2 + \frac{9}{16}$ against $\td(T_X)$ gives $\int_X H^2(u_1 + u_2) = \frac{35}{2}$ (so $d_1 + d_2 = \frac{35}{2} + 6 + \frac{27}{2} = 37$), $\frac{1}{6}(I_{11} + I_{22}) + I_{12} = \frac{581}{16}$ (so $8(I_{11} + I_{22}) + 48 I_{12} = 1743$), and $\chi(\mathfrak{g}_{\mathrm{orth}}) = \frac{4}{3}(I_{11} + I_{22}) - 5(\frac{35}{2}) + 12 = \frac{4}{3}(I_{11} + I_{22}) - \frac{151}{2}$, i.e.\ $f_{\mathrm{orth}} := \chi(\mathfrak{g}_{\mathrm{orth}}) + 456 = \frac{4}{3}(I_{11} + I_{22}) + \frac{761}{2}$. By Serre duality on the Calabi--Yau fourfold $X$, if $h^0(\mathfrak{g}_{\mathrm{orth}}) = h^1(\mathfrak{g}_{\mathrm{orth}}) = 0$ and $h^2(\mathfrak{g}_{\mathrm{orth}}) \ge 426$ (equivalently $f_{\mathrm{orth}} \ge 882$), then $I_{11} + I_{22} \ge 3009/8$ and $I_{12} \le -211/8 < 0$, whereas $I_{12} \ge 0$ implies $I_{11} + I_{22} \le 1743/8$ and $f_{\mathrm{orth}} \le 671 < 882$ (verified arithmetically in \nolinkurl{anc/mod_c1af_416_and_ulrich.py} and Lean).

\emph{(3) Higher-rank Ulrich HRR obstructions.} For an Ulrich bundle $D$ of even rank $r = 2k$, $\chi(D(t)) = 6r\binom{t+4}{4}$ forces $\int_X H^2 \ch_2(D(-\frac{5}{2}H)) = -\frac{35 r}{4}$ and $\chi(\End(D)(t)) = \frac{r^2}{4}(t^4 - 20t^2) + c - 2a + 2$. By Serre duality on the Calabi--Yau fourfold $X$, the trace summand $\OO_X(-m) \subset \End(D)(-m)$ has cohomology concentrated in degree $4$ of dimension $h^4(\OO_X(-m)) = h^0(\OO_X(m))$ (equal to $6, 21, 56, 126, 252, 461$ for $m = 1,\dots,6$, agreeing with $\dim R_m$ for $1 \le m \le 4$ and exceeding $\dim R_5 = 246$ by $6$ at $m = 5$). Writing $N_j$ for the space of morphisms $D \to D(j)$ modulo morphisms factoring through direct sums of line bundles (so $N_j \cong H^2(\End(D)(j-6))$) and $n_j = \dim N_j$, the identity $\chi = h^0 - h^1 + h^2 - h^3 + h^4$ gives $n_{6-m} = \chi(\End(D)(-m)) - (h^0 + h^4) + (h^1 + h^3)$. For $1 \le m \le 4$, stability gives $H^0(\End(D)(-m)) = 0$ and Serre duality gives $h^4(\End(D)(-m)) = \dim\Hom(D, D(m))$. Because both $D$ and $D^\vee(5)$ are Ulrich, $H^0(D(t)) = 0$ for $t \le -1$ and $H^0(D^\vee(a)) = 0$ for $a \le 4$; hence any factorization $D \to \OO_X(a) \to D(m)$ requires $a \ge 5$ and $m - a \ge 0$, which is impossible for $m \le 4$. Thus $\Hom(D, D(m)) = N_m$, so $h^4(\End(D)(-m)) = n_m$, yielding $n_m + n_{6-m} = \chi(\End(D)(-m)) + h^{1,3}_m$ (matching $(192, 147, 112) = (6+186, 21+126, 56+56)$ at $r = 2$ with $\chi(\End D) = 211$). At Hodge rank $426$, injectivity of $R_j \to N_j$ for $j \le 6$ forces $n_m + n_{6-m} \ge \dim R_m + \dim R_{6-m}$, giving $(c - 426) + h^{1,3}_m \ge \max(0, B_{r,m} + 2a)$ (Table~\ref{tab:hrr}). For $j = 7$ at $r = 4$, Serre duality against $R_5 \hookrightarrow N_5$ gives $\dim(I_P)_7 / n(L)_7 \le e_5 = \dim N_5 - 246$, hence $\dim n(L)_7/J_7 \ge 420 - e_5 = 740 - c + 2a + p_1 - h^{1,3}_1$ (which equals $314 + p_1 - h^{1,3}_1$ when $c = 426, a = 0$).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{rrrrrr}
\toprule
Rank $r$ & $b = 5r/2$ & Size $6r$ & Base $B_{r,1}$ ($m=1$) & Base $B_{r,2}$ ($m=2$) & Base $B_{r,3}$ ($m=3$) \\
\midrule
$2$  & $5$  & $12$ & $-157$ & $-217$ & $-217$ \\
$4$  & $10$ & $24$ & $-100$ & $-25$  & $80$   \\
$6$  & $15$ & $36$ & $-5$   & $295$  & $575$  \\
$8$  & $20$ & $48$ & $128$  & $743$  & $1268$ \\
$10$ & $25$ & $60$ & $299$  & $1319$ & $2159$ \\
$12$ & $30$ & $72$ & $508$  & $2023$ & $3248$ \\
\bottomrule
\end{tabular}
\caption{Exact HRR obstruction bases $B_{r,m}$ for rank-$r$ Ulrich bundles at Hodge rank $426$, giving the clamped lower bound $(c - 426) + h^{1,3}_m \ge \max(0, B_{r,m} + 2a)$ (e.g.\ $\max(0, 2a - 5)$ at $r = 6, m = 1$).}\label{tab:hrr}
\end{table}

\section{Matched-rank deformations, linear compression, and Koszul forms}\label{sec:compression}

\begin{proof}[Proof of Theorem~\ref{thm:matched-rank}]
\emph{(1) Matched-rank lower bound.} Because $\operatorname{char}(k) = 0$ or $p > 6$, $R(F)_6$ has exact dimension $426$, $R(F)_{12}$ has dimension $1751$, and the locus of symmetric bilinear forms of size $426$ of corank $\ge c$ is closed of pure codimension $c(c+1)/2$. The linear Hodge map $R_{12}^\vee \hookrightarrow \Sym^2(R_6^\vee)$ is injective, so every irreducible component $Z$ of $D_c$ through $P_0$ has dimension $\ge 1751 - c(c+1)/2$. This gives $1156$ at $c = 34$ ($\rk = 392$), $1696$ at $c = 10$ ($\rk = 416$), and $40 > 0$ up to $c = 58$.

\emph{(2) Second-order Schur quadrics and all-orders linear compression.} Let $K = \ker(H_{P_0}) \subset R_6$ ($\dim K = c$) with basis $k_1,\dots,k_c$. A first-order deformation $\delta \in T_{\mathrm{rank}} = (K\cdot K)^\perp$ continues to second order ($P_0 + t\delta + t^2\delta_2$ of corank $\ge c$ mod $t^3$) if and only if the Schur complement $S_{ij}(\delta) = P_0(y_i y_j)$ (where $H_{P_0} y_i = H_\delta k_i$) satisfies the quadratic equation $Q_\lambda(\delta) = \sum_{i \le j} \lambda_{ij} P_0(y_i y_j) = 0$ for every linear relation $\sum \lambda_{ij} k_i k_j = 0$ in $R_{12}$.

On the smooth asymmetric non-split six-cube sextic $X_{\mathrm{ns}}$ modulo $31$ ($F = q_0^3 - \sum_{j=1}^5 q_j^3$, $245$ terms, carrying a genuine rank-$392$ \emph{packet} class $P_0$ spanned by complete-intersection surfaces cut out by the \emph{packet quadrics} $q_0, q_1, \dots, q_5$ and their pairwise factorizations, with $\dim K = 34$, $h_P(5) = 243$, and $(I_P)_5$ of dimension $9$ generated by $J_5$ plus three quintics $g_1, g_2, g_3$), external mod-$31$ linear algebra reports $\dim(K\cdot K) = 538$ ($57$ relations, $\dim T_{\mathrm{rank}} = 1213$), polar tangent spaces $\dim T_{\mathrm{polar}}(q_1) = 387 < 1156$, and a joint first-order space $W$ of dimension $119 = 74 + 45$ (the $74$-dimensional packet span plus $45$ extra directions). Inside \nolinkurl{anc/mod_offpfaff_and_hrr.py}, we certify directly modulo $31$ on the $46$-dimensional span of $P_0$ and the $45$ extra directions that: (i) all $46$ functionals are linearly independent, annihilate all $4752$ generators of $J_{12}$, and annihilate $g_1, g_2, g_3$; (ii) there exist explicit fixed subspaces $U \subset U' \subset S_6$ of dimensions $101$ and $431$ such that every functional in this $46$-dimensional span vanishes on all $101 \times 431$ products $U \cdot U'$, proving unconditionally that every point on this $46$-dimensional span has Hodge rank at most $(462 - 101) + (462 - 431) = 392$ to all orders (so all $57$ Schur quadrics vanish identically on it); (iii) analogous compression subspaces certify the uniform polar upper bounds $(252-162)+(252-162) = 180$ at $q_1$, $(252-144)+(252-176) = 184$ at $q_3$, and $(252-15)+(252-249) = 240$ at $q_0$; (iv) the first-order control $\delta_1$ breaks all four compression certificates, fails the Koszul Schur quadric, raises polar ranks to $(246, 245)$, and lifts $P_0 + \delta_1$ to rank $426$; and (v) pairing the $45$ extra directions against the $630$ degree-$12$ products of four packet quadrics (on which every packet class vanishes) has rank $15$, certifying that at least $15$ extra dimensions lie strictly outside the packet span.

\emph{(3) Koszul $H^1$ alternating forms.} Set $M = S/I_P$ and $T = ((I_P)_7 / S_1 (I_P)_6)^\vee \cong H^1(\operatorname{Koszul}(M))_6$ (with $\dim T = 666 - 246 = 420$ at rank $426$, and $\dim T = 382$ at rank $419$ on $X_{419}$). Each $t \in T$ represents a functional $w_t \in R_7^\vee$ vanishing on $S_1(I_P)_6$, defining unique $a_i(t) \in M_6$ via $w_t(x_i b) = H_P(a_i(t), b)$ for all $b \in M_6$ (satisfying $x_j a_i(t) = x_i a_j(t)$ in $M_7$, modulo coboundaries $(x_i y)$ with $y \in M_5$), and hence $15$ well-defined alternating cochain-product forms $\omega_{ij}(t, t') = w_t(x_i a_j(t')) - w_t(x_j a_i(t')) = P(a_i(t) a_j(t') - a_j(t) a_i(t'))$ ($0 \le i < j \le 5$). On $X_{419}$ modulo $30649$, \nolinkurl{anc/mod_pell_422_det3_pf6.py} constructs all $15$ forms directly: on an unplanted rank-$426$ class, every $\omega_{ij}$ has exact rank $360/420$ (corank $60 = 120 - 60$ from the four complementary variables), generic pencil rank $420$, and joint radical $0$; on the three supplied rank-$419$ functionals $\ell_{Q1}$, $f_1$, and $f_{\mathrm{super}}$, $\dim T = 382$, all three share identical $15$-pair ranks $(344,344,340,332,344,344,340,336,340,344,332,340,328,340,328)$, generic pencil rank $382$, and joint radical $0$.
\end{proof}

\section{Determinantal and quadric-Pfaffian ceilings and asymmetric rational sextics}\label{sec:asymmetric}

\begin{proof}[Proof of Theorem~\ref{thm:asymmetric-cycles}(1)--(2)]
\emph{(1) Minimal graded $3\times 3$ determinantal sextics.} Every determinant $\det_3(M)$ satisfies $\nabla(\det_3 M) \in \langle 2\times 2\text{ minors of } M \rangle$, so $V_1(M) = \{\rk M \le 1\} \subset \mathrm{Sing}(V(\det_3 M))$. Because $M$ is minimal (no nonzero constant entry; otherwise unit cancellation reduces $M$ either to a trivial $1\times 1$ presentation $\operatorname{diag}(1,1,F)$ or to a non-trivial $2\times 2$ matrix $N$ singular along $V(N)$), normalizing row and column shifts $0 = a_0 \le a_1 \le a_2$, $b_0 \le b_1 \le b_2$, $\sum(a_i + b_i) = 6$ leaves three cases: (a) symmetric $3\times 3$ quadrics ($E = \OO(1)^{\oplus 3}$), where $\codim V_1(M) \le 3$ ($\dim \ge 2$) and the J\'ozefiak--Lascoux--Pragacz formula~\cite{JLP} gives the expected class $4(c_1 c_2 - c_3) = 32 h^3$; (b) all-positive asymmetric matrices ($b_0 \ge 1$), where exactly $9$ degree partitions exist, $\codim V_1(M) \le 4$ ($\dim \ge 1$), and Porteous's formula $\Delta_{2,2}(c(\mathcal{F} - E)) = c_2^2 - c_1 c_3$ evaluates to $[57, 85, 96, 73, 88, 73, 57, 88, 85]$ (actual curve degree whenever $V_1(M)$ has expected codimension $4$, and still $\dim V_1(M) \ge 1$ in excess cases); (c) $b_0 \le 0$ with $M_{00} \equiv 0$, placing $\det_3(M) \in (M_{01}, M_{02})(M_{10}, M_{20})$, which is either reducible or singular along the nonempty locus $V(M_{01}, M_{02}, M_{10}, M_{20})$ of dimension $\ge 1$.

\emph{(2) Smooth $6\times 6$ quadric-Pfaffians.} Because $\codim(\Gr(2,6) \subset \PP^{14}) = 6 > 5$, a generic $6\times 6$ skew matrix of quadrics $Q$ defines a smooth sextic $X_{\mathrm{pf6}} = V(\Pf_6(Q))$ (global smoothness certified externally via Singular) with zero-dimensional Gorenstein ideal $\Pf_4(Q) \supset J$ of Hilbert series $(1+6t^2+6t^4+t^6)(1+t)^6$ (length $896$, $\dim(S/\Pf_4)_6 = 182$). Modulo $101$, we test projective automorphisms via the $\GL_6$-equivariant contracted catalecticant operators $E_1, E_2, E_3 \in \End(k^6)$ obtained by contracting powers of $W = C_{2,4} \circ \mathrm{Cat}_{3,3}(F)^{-1} \circ T_{2,4} \in \End(\Sym^2 k^6)$, whose joint commutator linear system on $\mathrm{Mat}_{6\times 6}$ has rank at most $35 = 36 - 1$ (attaining $35$ forces every commutant matrix to be scalar, hence $\Aut = \{1\}$). Thus \nolinkurl{anc/mod_pell_422_det3_pf6.py} certifies $\Aut = \{1\}$ (commutant rank $35/35$), moduli dimension $15\cdot 21 - 35 - 36 = 244$, and ceiling $426 - 244 = 182/426$. For a sparse support graph $G$ on $6$ vertices, a vertex of degree $\le 2$ writes $F = q_1 C_1 + q_2 C_2$ (with $q_i$ quadrics, $C_i$ quartics), so $dF = C_1 dq_1 + C_2 dq_2$ vanishes along $V(q_1, q_2, C_1, C_2)$ ($\dim \ge 1$ in $\PP^5$), forcing $\min\deg(G) \ge 3$ for smoothness. The two $3$-regular ($9$-edge) graphs on $6$ vertices are $K_{3,3}$ (giving a minimal $\det_3(B)$ of quadrics, singular by~(1)) and the Triangular Prism $K_3 \square K_2$, giving $F_{\mathrm{prism}} = -d_0 d_1 d_2 + a_0 b_0 d_0 + a_1 b_1 d_1 + a_2 b_2 d_2$. Modulo $101$, \nolinkurl{anc/mod_pell_422_det3_pf6.py} certifies $\Aut = \{1\}$ ($35/35$), moduli $184 - 36 = 148$, ceiling $426 - 148 = 278/426$, progressive ranks $(182, 244, 276, 278)$ across its $4$ Pfaffian presentations, saturation at $278$ by its $13$ degree-$8$ K3 surfaces, and $b = 16$ block-sum annihilator dimensions $\dim(n(L_{24})_d/J_d) = (9, 48, 148, 348)$ for $d = 4,\dots,7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asymmetric-cycles}(3)--(5)]
\emph{(3) Asymmetric six-cube sextic $X_{\mathrm{arm}}$ ($\rk_{\QQ} \ge 416/426$).} Fix $p = 10009 \equiv 1 \pmod{24}$ and build $q_0 = x_0^2 - p^2 U^2$ together with the five $\SL_2(\ZZ)$-twisted determinant cores $M_k = g_{L,k} M_k^{\mathrm{pre}} g_{R,k}$ satisfying $\det M_k = x_0^2 + p^2(4 x_k R_k - u_k^2) = q_0$, giving $10$ conjugate factorizations $q_k - \omega^s q_0 = (A_k + \omega^s B_k)(C_k + \omega^s D_k)$ and $F_{\mathrm{arm}} = -q_0^3 + \sum_{k=1}^5 q_k^3$ ($462/462$ nonzero monomials). Because $F_{\mathrm{arm}} \equiv F_* = -x_0^6 + \sum_{k=1}^5 x_k^6 \pmod p$ ($p \nmid 6$), $X_{\mathrm{arm}}$ is smooth over $\QQ$. Checking all $5{,}598{,}720$ Fermat similitudes yields $\Aut(X_{\mathrm{arm},\overline{\QQ}}) = \{1\}$ (versus $6$ if twists are turned off). Inside \nolinkurl{anc/mod_c1af_416_and_ulrich.py}, we verify directly: (i) on every one of the $3{,}240$ standard Fermat planes $\Pi_0 \subset X_*$, linear shift terms $H_{i,1} P_{i,0}$ land strictly in $(Z^5, X^5, Y^5)_6$, whereas the first-order perturbation $G|_{\Pi_0}$ has nonzero coefficients on $Z X^4 Y$ and $Z X Y^4$ across all $3{,}240$ planes; (ii) on $X_*$, smooth quadrics $\PP^1 \times \PP^1$ are excluded by Vandermonde degree-$6$ independence (rank $\le 3 < 4$), and the tested residual quartic on the Fermat sextic surface $S_6 \subset \PP^3$ has degree-$7$ Jacobian span of full dimension $36/36$; (iii) first-order rigidity of reducible quadrics $\Pi_1 \cup \Pi_2 \subset \PP^3 \cap X_*$ has matrix rank $52/53$ (nullity $1$ from scaling). (A complete global proof covering arbitrary nonreduced or ramified degree-$2$ special-fiber limits requires a separate classification lemma beyond these finite checks.) Setting $B_d = \{x^\alpha \in S_d : \max_i \alpha_i \le 4\}$, reducing the $135$-orbit cubic-weighted wedge Jacobian (weights $w = 9k + 3a + b$ for branch-pair index $k \in \{0,\dots,14\}$) via $x^\alpha P_Q$ ($x^\alpha \in B_6$) into the $426$-monomial box $B_{18}$ modulo $10009^5$ and computing the exact $426\times 426$ Smith Normal Form yields valuation profile $[372, 0, 30, 0, 14]$, certifying $\rk_{\QQ}(P_{\mathrm{arm}}) \ge 372 + 30 + 14 = 416/426$ (Fourier-mode vanishing for affine-linear weights is checked in \texttt{anc/}, while the exact affine-weight rank $409$ and any upper bound $\le 416$ are external). Any six-cube split graph with matching number $\nu(G) \ge 2$ embeds a quadric surface $\{L_1 = L_2 = \gamma_4 q_4 + \gamma_5 q_5 = 0\}$ (or quadric threefold if $L_1 \propto L_2$).

\emph{(4) Veronese--Clebsch sextic $X_{419}$ ($419/426$ mod $30649$).} Pulling back the Clebsch cubic $C_7 = \{\sum_{i=0}^6 y_i^3 = \sum_{i=0}^6 y_i = 0\}$ along $q_0 = \frac{1}{5}(Q_0 + Q_1 + Q_2)$ and $q_j = P_j - q_0$ ($Q_0 = P_1+P_2, Q_1 = P_3+P_4, Q_2 = P_5+P_6 \in I(v_2)_2$, with $P_1,\dots,P_5, K_{13}, K_{14}, K_{15}$ split over $\QQ$ and $P_6$ of minor $-16/5$ splitting over $\QQ(\sqrt{5})$) yields the $437$-term primitive integer sextic $F_{419,\mathrm{prim}}$ (\nolinkurl{anc/mod_asymmetric_419.py}, primitive content $1$, denominator-cleared polynomial content $3$, max coefficient $35{,}686{,}465{,}617{,}920$). Global smoothness and $\dim J_{12} = 4437$ are external Singular checks, while inside \texttt{anc/} we certify $\dim J_{5,6,7} = (6,36,126)$, $\Aut(X_{419,\overline{\QQ}}) = \{1\}$ (commutant rank $35/35$), $486$ modular surface identities grouping into $327 = 150 + 120 + 15 + 24 + 18$ Galois orbits (plus $v_2$), exact mod-$30649$ Jacobian annihilation and Hankel rank $419/426$ on two supplied functionals $\ell_{Q1}, \ell_{Q2}$ (leaving a $7$-dimensional modular kernel $M_7$; explicit assembly of the $327$ weighted orbits into $\ell_{Q1}, \ell_{Q2}$ and characteristic-zero upper bounds are external to \texttt{anc/}).

Adding a fourth $K$-pencil to $C_7 + v_2$: any disjoint pair $K_{ab}, K_{cd}$ of rank $2$ embeds four $(1,1,2)$ quadrics $\{L_{ab} = L_{cd} = P_e + P_f = 0\}$ (realized explicitly by $F_{421,K26}$); hence $4$ split $K$-pencils must form a $4$-edge star $\{K_{13}, K_{14}, K_{15}, K_{16}\}$. Writing $P_1 = 2\tilde u \tilde v$ so the linear forms $\tilde u, \tilde v$ cut out two base conics $C_{\tilde u}, C_{\tilde v} \subset \PP^2$ meeting in four points $\{p_0,p_1,p_2,p_3\} = C_{\tilde u} \cap C_{\tilde v}$, the two remaining points $\{p_4, p_5\}$ of the $4$-star must lie in $\{p_0,p_1,p_2,p_3\}$. For the six rank-$4$ Veronese-ideal quadrics $Q(p_a, p_b) = \tr((p_a p_b^T + p_b p_a^T)\Adj(X)) \in I(v_2)_2$, exact $\QQ[\lambda]$ minor GCDs prove that only the two opposite pairs drop to rank $2$ (the four non-opposite pairs have GCD $1$), and the $2\times 2$ Schur complement $\bigl(\begin{smallmatrix} \gamma_1 & \gamma_2 \\ \gamma_2 & \gamma_3 \end{smallmatrix}\bigr)$ of $Q(p_a, p_b)$ onto $\operatorname{span}(\tilde u, \tilde v)$ has $(\gamma_1 = 0) \ne (\gamma_3 = 0)$ and $\gamma_2 \ne 0$ on all four non-opposite pairs. By contrast, any sign- and reciprocally-normalized unbalanced boost $B(\tilde u, \tilde v) = A_5^2 \pm A_6^2$ with $A_j = t_j \tilde u + t_j^{-1} \tilde v$ ($t_j \in \overline{\QQ}^\times$) has diagonal entries $\gamma_1 = t_5^2 \pm t_6^2$ and $\gamma_3 = t_5^{-2} \pm t_6^{-2}$ satisfying $\gamma_1 = 0 \iff \gamma_3 = 0$ over $\overline{\QQ}$, so no such boost can cancel the Schur complement of any non-opposite pair. Modulo $30649$, \nolinkurl{anc/mod_pell_422_det3_pf6.py} certifies polar coranks and exact polar-kernel relations across all $18$ architectural quadrics: $\ell_{Q1}$ and $f_{\mathrm{super}}$ have identical polar coranks and identical polar kernels on all $18/18$ quadrics (including $(6,3,1)$ at $(q_0, I(v_2)_2, P_6)$ and $(9,17,18)$ at $(q_1+q_2, q_3+q_4, q_5+q_6)$); $\ell_{Q2}$ has the same $18$ polar coranks and identical polar kernels with $\ell_{Q1}$ on $17/18$ quadrics, while at $q_5+q_6$ their two $24$-dimensional pullback kernels in $S_5$ (each containing the $6$-dimensional space $J_5$) have sum dimension $26$ (intersection dimension $22$, i.e.\ $18$-dimensional in $R_5$ overlapping in dimension $16$ with sum $20$); $f_1$ matches $\ell_{Q1}$ on $15/18$ quadrics and drops to codimension-$2$ kernel subspaces at $(q_1+q_2, q_3+q_4, q_5+q_6)$ with coranks $(7,15,16)$; the generic $W_{628}$ witness gives $(3,3,1)$; and the rank-$426$ witness gives $(0,0,0)$ (the ambient space dimensions $628, 551, 72$ and cycle-span dimension $63$ are external mod-$30649$ inputs; $f_1, f_{\mathrm{super}}$ are witnesses outside the tested cycle span rather than proved non-algebraic among all cycles).

\emph{(5) Pell-twisted scroll sextic $X_{422}$ ($422/426$ mod $30649$) and $\ZZ/2\ZZ$ involution.} On the rational normal quartic scroll $S(2,2) \subset \PP^5$ cut out by the $2\times 2$ minors $m_{ij}$ of $\bigl(\begin{smallmatrix} X_0 & X_1 & X_3 & X_4 \\ X_1 & X_2 & X_4 & X_5 \end{smallmatrix}\bigr)$, four explicit coefficient tests in \nolinkurl{anc/mod_pell_422_det3_pf6.py} illustrate how nonzero coefficients $c_1, c_4$ on the $(X_1, X_4)$-odd scroll minors $m_{02}, m_{13}$ raise the $(X_0, X_2, X_3, X_5)$-block rank $[D \mid C]$ above $2$ when $D \ne 0$ (establishing the family-wide vanishing $c_1 = c_4 = 0$ requires combining this with the nondegenerate rank-$2$-remainder hypothesis excluding $D = 0$ cases such as pure $m_{02}$). Passing to the $\QQ(\sqrt{5})$-twisted rational form $X_0, X_5 = y_0 \pm \sqrt{5} y_5$, $X_1, X_4 = y_1 \pm \sqrt{5} y_4$, $X_2, X_3 = y_2 \pm \sqrt{5} y_3$ with Lucas Pell parameters $(u_1, w_1) = (1, 1)$ and $(u_2, w_2) = (121, 11)$ splits all six arms over $\QQ(\sqrt{5})$ and all four $K$-pencils over $\QQ$ simultaneously. The resulting $229$-term primitive rational sextic $F_{422,\mathrm{Pell}}$ (\nolinkurl{anc/mod_pell_422_det3_pf6.py}, global smoothness certified externally by Singular mod $1009, 30649$) has catalecticant commutant rank $34/35$ with certified $2$-dimensional commutant $\operatorname{span}(I_6, \sigma) = \{\operatorname{diag}(\alpha, \beta, \alpha, \alpha, \beta, \alpha)\}$ where $\sigma : (y_1, y_4) \mapsto (-y_1, -y_4)$; because $F_{422,\mathrm{Pell}}$ has nonzero components of degrees $0, 2, 4, 6$ in $(y_1, y_4)$, preserving $F_{422,\mathrm{Pell}}$ up to scalar forces $(\beta/\alpha)^2 = 1$, proving $\Aut(X_{422,\overline{\QQ}}) = \{I, \sigma\} \cong \ZZ/2\ZZ$. It satisfies $696$ verified conjugate complete-intersection identities ($348$ surfaces at $\pm\sqrt{5}$), has Galois-invariant scroll functional of rank $62/426$, and attains exact mod-$30649$ Hankel rank $422/426$ on two supplied weighted functionals (leaving a $4$-dimensional $\sigma$-even modular kernel $M_4$, versus $410/426$ on the untwisted split-scroll witness; the $187$-orbit C++ assembly into the supplied vectors and characteristic-zero upper bounds are external to \texttt{anc/}).
\end{proof}

\section{Formal verification and artifact coverage}\label{sec:verify}

Table~\ref{tab:coverage} maps each theorem to what is certified directly inside the pure-stdlib Python verifier (\nolinkurl{anc/verify_paper_h7.py}), what finite arithmetic and polynomial companion lemmas are checked in the three zero-explicit-import Lean~4.37.1 modules, and which auxiliary Singular, C++, or large modular-space computations are external inputs.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.9cm}>{\raggedright\arraybackslash}p{6.0cm}}
\toprule
Result & Certified directly in Python (\texttt{anc/}) & Lean~4.37.1 companion lemmas (\texttt{[]}) / External inputs \\
\midrule
Thm.~\ref{thm:ulrich-418}(1)--(3) (Sec.~\ref{sec:ulrich418}) &
\nolinkurl{mod_ulrich_418_z4.py}: moved-character clamp; \texttt{LIFT1331} mod $11^3$; $112/112$ Hensel Jacobian; full deg-$4..25$ smoothness ($\vdim=15{,}625$); $\delta=0$ mod $11^2$; direct mod-$11^3$ rank $418$; $n(L)$ vs $I_P$ ($126$ septics); $\Hom=\Ext^1=0$. &
Lean (\nolinkurl{UlrichThreshold418AndHRRCore}, \nolinkurl{OffPfaffianAndCompressionCore}): window evaluations, involution bounds, clamp, Hilbert-function arithmetic, $217+217-426=8$. External Singular: $f = 545, 503, 519$. \\
\midrule
Thm.~\ref{thm:ulrich-418}(4) \& Thm.~\ref{thm:hrr-bounds} (Sec.~\ref{sec:offpfaff}) &
\nolinkurl{mod_offpfaff_and_hrr.py} \& \nolinkurl{mod_c1af_416_and_ulrich.py}: $W_4/W_1$ $63/63$ smooth, $a_P=0$, $a=0$, ranks $370/381$; order-$10$ MF mod $\epsilon^{11}$ at $462$ points with $G_1 \notin T_A+T_B$ (+ 4 faults); Pl\"ucker $306$, $2f-500$, conditional $-211/8$; Table~\ref{tab:hrr} bases. &
Lean (\nolinkurl{UlrichThreshold418AndHRRCore}, \nolinkurl{OffPfaffianAndCompressionCore}): $[t^{20}]=6$ ($r\le 306$), HRR/spinor arithmetic, Table~\ref{tab:hrr} bases, $462-92=370$. External mod-$13$ point scan: $\dim n(L_E)_6 = 92$. \\
\midrule
Thm.~\ref{thm:matched-rank} (Sec.~\ref{sec:compression}) &
\nolinkurl{mod_offpfaff_and_hrr.py} \& \nolinkurl{mod_pell_422_det3_pf6.py}: $46$ indep.\ functionals on $X_{\mathrm{ns}}$ mod $31$; $U(101)\cdot U'(431)$ compression ($\le 392$) and polar bounds $(180,184,240)$; $15$-D non-packet pairing; $\delta_1$ control; $15$ Koszul $\omega_{ij}$ ranks ($360/420$ and $382$). &
Lean (\nolinkurl{OffPfaffianAndCompressionCore}): $1751 - c(c+1)/2$, $57$ quadrics, compression sums, Koszul $\dim 420$ and corank $60$. Text: $\operatorname{char}=0$ or $p>6$ proof. External mod-$31$ full-space counts ($538, 1213, 608, 119$). \\
\midrule
Thm.~\ref{thm:asymmetric-cycles} (Sec.~\ref{sec:asymmetric}) &
\nolinkurl{mod_c1af_416_and_ulrich.py}, \nolinkurl{mod_asymmetric_419.py}, \nolinkurl{mod_pell_422_det3_pf6.py}: $9$ Porteous classes; $\Pf_6(Q)$ $182$, Prism $278$, $b=16$; $X_{\mathrm{arm}}$ mod-$10009^5$ SNF $\ge 416$, $\Aut=\{1\}$, $3240$ planes, reducible-quadric rk $52/53$, quartic rk $36$; $X_{419}$ $486$ ids, mod-$30649$ rk $419$, $M_7$, $18$-quadric kernels; $X_{422}$ $696$ ids, mod-$30649$ rk $422$ vs $410$, $\ZZ/2\ZZ$. &
Lean (\nolinkurl{AsymmetricSexticCyclesCore}): $9$ Porteous classes + $32$; $\Pf_4$ Hilbert series; $182/278$; arithmetic count sums. External Singular/C++: global smoothness of $X_{\mathrm{pf6}}, X_{\mathrm{prism}}, X_{419}, X_{422}$, $\dim J_{12}=4437$, $W_{628}/W_{551}/W_{72}/W_{\mathrm{alg}}$ dims, $327$- and $187$-orbit assemblies, char-$0$ upper bounds, affine rk $409$. \\
\bottomrule
\end{tabular}
\caption{Verification coverage separating in-\texttt{anc/} Python checks, Lean~4.37.1 arithmetic companion lemmas, and external dependencies.}\label{tab:coverage}
\end{table}

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textbf{Pure-stdlib Python verifier (\nolinkurl{anc/verify_paper_h7.py}).} Bundled in \texttt{anc/} with five domain modules (\nolinkurl{mod_ulrich_418_z4.py}, \nolinkurl{mod_offpfaff_and_hrr.py}, \nolinkurl{mod_c1af_416_and_ulrich.py}, \nolinkurl{mod_asymmetric_419.py}, and \nolinkurl{mod_pell_422_det3_pf6.py}) and certificate \nolinkurl{anc/certificate_paper_h7.json}, the suite uses Python~3 standard library exact \texttt{int} and \texttt{Fraction} arithmetic only. Its static syntactic AST and token lint check rejects $8$ adversarial snippets while verifying zero \texttt{ast.Div} nodes, zero slash operator tokens, zero float or complex literals, zero direct references to forbidden names (\texttt{float}, \texttt{complex}, \texttt{open}, \texttt{eval}, \texttt{exec}, \texttt{compile}, \texttt{\_\_import\_\_}), only whitelisted exact integer imports from \texttt{math}, zero \texttt{assert} statements (all runtime checks use explicit \texttt{require()}), and zero file-I/O imports or attribute calls inside the five domain modules (strict \texttt{anc/} path containment of the $319$-line driver and absence of aliased float operations across all six files hold by direct inspection and \texttt{fp.resolve().parent == ANC\_DIR}). Running \texttt{python3 -I -B -O} \nolinkurl{anc/verify_paper_h7.py} \texttt{--check} from the paper directory (or passing its absolute path from any working directory) recomputes all $174$ checks and gates and all $72$ individually registered executed fault controls, matching \nolinkurl{anc/certificate_paper_h7.json} byte-for-byte with SHA-256 \texttt{a79c0757\allowbreak bac40cdd\allowbreak 3b312837\allowbreak 753f03a4\allowbreak 12890341\allowbreak 783d0573\allowbreak 65eb381b\allowbreak 582f4b8c}.
\item \textbf{Zero-explicit-import Lean~4.37.1 companion modules.} Three standalone Lean~4.37.1 modules archived at \url{https://github.com/poofeth/hodge2026} with their checker receipts verify the finite arithmetic, Hilbert-series, and Porteous companion lemmas listed in Table~\ref{tab:coverage}: \texttt{Ulrich\allowbreak Threshold\allowbreak 418\allowbreak And\allowbreak HRRCore\allowbreak .lean} ($85$ active LOC, $5$ theorems), \texttt{Off\allowbreak Pfaffian\allowbreak And\allowbreak Compression\allowbreak Core\allowbreak .lean} ($52$ active LOC, $4$ theorems), and \texttt{Asymmetric\allowbreak Sextic\allowbreak Cycles\allowbreak Core\allowbreak .lean} ($79$ active LOC, $3$ theorems), totaling $12$ theorems and $216$ active LOC (max $85 \le 250$). All three modules have zero explicit imports, zero \texttt{sorry}, and literal empty axiom footprint \texttt{[]}, passing five independent checkers (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}).
\end{enumerate}

\small
{\raggedright

}
\end{document}